\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=27mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,enumitem}
\usepackage[authoryear,round]{natbib}
\PassOptionsToPackage{hyphens}{url}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{fancyhdr}
\setlist{nosep}
\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\M}{\mathcal M}
\newcommand{\J}{\mathcal J}
\newcommand{\D}{\mathcal D}
\newcommand{\workbenchurl}{https://github.com/KokunoYumeto/schemes-and-moduli-workbench}
\newcommand{\recordurl}{https://github.com/KokunoYumeto/mathematics-workbenches}
\title{Lidskii's trace formula follows from Grothendieck's 1956 theory of Fredholm determinants\thanks{AI-produced. The results were found, proved and first written by runs of
GPT-6 Astra (OpenAI), ChatGPT Pro mode; version~4 was rewritten in full by Claude Opus~5.5 (Anthropic) at effort
max. The closing section says who proved, wrote and checked what. No human has checked this text. To the extent that
any rights exist in it, they are dedicated to the public domain under CC0~1.0.}}
\author{}
\date{Version 5, 7 December 2026}
\begin{document}
\maketitle

\begin{abstract}
Undated notes of Grothendieck on Fredholm determinants, kept in the Montpellier archive, contain an argument for the
trace formula $\Tr T=\sum_j\lambda_j(T)$ for trace-class operators on a Hilbert space, the theorem proved by Lidskii
in 1959, and claims about determinants of trace-class perturbations of the identity in von Neumann algebras of
infinite trace. We show that Lidskii's theorem follows from the foundations Grothendieck published in 1956 (the
multilinear determinant coefficients, their vanishing on operators of small rank, the Hilbert estimate and the zero
theorem), by a finite-rank tail estimate, a zero-free logarithm for quasinilpotent operators and a quotient by the
generalized eigenspaces, and we identify the corrections that the notes' own three-sector argument needs. For the
semifinite determinant we use its known multiplicativity, including noninvertible elements (Brown; Azamov), prove
upper semicontinuity on the positive cone for the trace norm alone, and show by examples that decreasing
rearrangements, unrestricted scalar extensions and trace-norm continuity all fail. We also determine what the dated
printed sources establish. No priority is claimed for the classical results. Produced by GPT-6 Astra (OpenAI,
ChatGPT Pro mode) and rewritten by Claude Opus~5.5 (Anthropic) at effort max; no human has checked it.
\end{abstract}

\section{Introduction}

\subsection{Two questions in Grothendieck's notes}

For a complex Hilbert space $H$ let $\mathcal S_1(H)$ be the trace-class operators, with trace norm
$\|T\|_1=\Tr|T|$ and $|T|=(T^*T)^{1/2}$. The nonzero eigenvalues $\lambda_j(T)$ are always listed with algebraic
multiplicity. Set
\[
 a_0(T)=1,\qquad a_n(T)=\Tr\bigl(\textstyle\bigwedge^nT\bigr),\qquad F_T(z)=\sum_{n\geq0}a_n(T)z^n=\det(1+zT),
\]
the Fredholm determinant, with the plus sign.

Grothendieck's undated notes on trace and determinant (Montpellier archive, cote~1, chiefly scans 027--031, 036,
071, 079--080 and 111--112; \citealp{ArchiveTrace}) address two questions. The first is the trace formula for a
trace-class operator that need not be normal: the sum of the diagonal of $T$ in any orthonormal basis equals the
sum of its eigenvalues, even when the generalized eigenvectors do not span $H$. This is Lidskii's theorem. On
scans~111--112 the notes argue for it by multiplying three rotated copies of the determinant to kill a linear
exponential factor. The second question is which scalar determinant stays multiplicative for operators $1+K$, with
$K$ of finite trace, in a von Neumann algebra whose trace is infinite: the exponential of the trace of the
spectral logarithm, or a formula through decreasing rearrangements of singular values, which the notes use on
scans~027--031 and~036. The two questions turn on different distinctions: eigenvalues against singular values in
the first, a spectral integral against a rearrangement in the second.

\subsection{What is known}

\begin{theorem}[Lidskii's trace formula; known]\label{thm-lidskii-known}
For every $T\in\mathcal S_1(H)$ on any complex Hilbert space,
\[
 \sum_j|\lambda_j(T)|\leq\|T\|_1,\qquad F_T(z)=\prod_j\bigl(1+z\lambda_j(T)\bigr),\qquad \Tr T=\sum_j\lambda_j(T),
\]
the product converging locally uniformly and the sum absolutely. No normality or separability is needed.
\end{theorem}

This is Lidskii's Theorem~1 \citep[pp.~485--487]{Lidskii1959}; a complete determinant proof, with the analytic
lemma isolated, is \citet[Theorems~2.3, 3.4, 4.1--4.2 and Corollary~4.3, pp.~251, 254, 257--258]{Simon1977}. For
a nonseparable $H$, the closed space spanned by the ranges of $T$ and $T^*$ is separable and reducing, and $T$
vanishes on its orthogonal complement, so the separable statement gives the general one.

Now let $\M$ be a von Neumann algebra with a faithful normal semifinite trace $\tau$, and put
\[
 \J=\{K\in\M:\tau(|K|)<\infty\},\qquad\D=1+\J,\qquad \|K\|_1=\tau(|K|).
\]
The logarithm of a positive operator is taken by Borel functional calculus, and its trace is the difference of the
integrals of its positive and negative parts whenever the positive one is finite; the negative one may be
infinite, and $\exp(-\infty)=0$.

\begin{theorem}[The spectral-logarithm determinant; known]\label{thm-fk-known}
For $A\in\D$ the positive part of $\log|A|$ has finite trace, so $\Delta_\tau(A)=\exp\tau(\log|A|)\in[0,\infty)$ is
defined. For all $A,B\in\D$, invertible or not,
\[
 \Delta_\tau(AB)=\Delta_\tau(A)\Delta_\tau(B),\qquad\Delta_\tau(A^*)=\Delta_\tau(A).
\]
In particular $\Delta_\tau(B^*A^*AB)=\Delta_\tau(A^*A)\Delta_\tau(B^*B)$. If $\tau(1)<\infty$ then $\D=\M$ and this
holds for all bounded operators of $\M$.
\end{theorem}

We use \citet[Definition~1.7.9, Lemma~1.7.11 and Proposition~1.7.19, pp.~57--58, 63--64]{Azamov2008} for the
definition, the adjoint invariance and the multiplicativity, zero values included, with the definition and
continuity-proof corrections given in Section~\ref{sec-semifinite}. Azamov credits the earlier work
of \citet{Brown1986}; our attribution to Brown is through Azamov's account, not a reading of Brown's proof. For
invertible elements the same determinant and product law are \citet[Definition~7.4 and Propositions~7.5--7.6,
pp.~204--205]{HKS2018}, and the finite-trace case is the Fuglede--Kadison theory surveyed by \citet[\S3]{deLaHarpe2013}.
Azamov's semicontinuity statement, Proposition~1.7.18 (pp.~62--63), is for the topology of \S1.3.6 (p.~18), the sum
of the operator and trace norms. Fack's determinant \emph{function} cuts off the decreasing singular values at a
finite level; his Remark~1.5 separates its infinite-cutoff limit from the spectral logarithm, and his Theorem~1.6
proves that the function is submultiplicative \citep[pp.~218--220]{Fack1983}. Neither identifies the two definitions
in infinite trace.

\subsection{What is proved here}

The first result isolates a complete argument from Grothendieck's printed foundations. Their coefficient
normalization, vanishing rule and Hilbert estimate are \citet[Chapter~I, \S2, equations~(1)--(4), p.~328;
Chapter~I, \S1, Proposition~1 and corollary, p.~327; Chapter~II, \S2, Proposition~1 and the Hilbert remark,
pp.~346--348]{Groth1956Fredholm}, and the zero and multiplicity statements are Chapter~II, \S4, Theorem~2 and
corollary, pp.~354--355, and Theorem~4, pp.~359--361.

\begin{maintheorem}[Lidskii's theorem from the 1956 foundations]\label{thm-foundations}
Suppose the determinant coefficients on $\mathcal S_1(H)$ are given by continuous symmetric multilinear forms
$a_n(T_1,\ldots,T_n)$ with $a_1(T)=\Tr T$ and
\[
 |a_n(T_1,\ldots,T_n)|\leq\frac1{n!}\prod_{i=1}^n\|T_i\|_1,
\]
which vanish whenever more than $\operatorname{rank}R$ of the arguments equal one finite-rank operator $R$. Suppose
also that the zeros of $F_T$ are exactly the $-1/\lambda_j(T)$, with algebraic multiplicity, and use the Riesz
decomposition of compact operators. Then $\Tr T=\sum_j\lambda_j(T)$, with absolute convergence, on every complex
Hilbert space.
\end{maintheorem}

These inputs appear in the 1956 Fredholm article. The three-step proof that follows is supplied here;
we do not attribute that proof to the article.
It has three steps. A finite-rank approximation $T=A+R$ with $\|R\|_1$ small shows that $F_T$ grows more slowly than
$e^{\epsilon|z|}$ for every $\epsilon>0$, because terms with more copies of $A$ than its rank vanish. If $T$ is
quasinilpotent, the zero theorem makes $F_T$ zero-free, so $F_T=e^h$ with $\Re h(z)\leq\epsilon|z|+C_\epsilon$;
the Borel--Carath\'eodory bound then forces $h$ to be constant, hence $\Tr T=0$. For general $T$, the closed span $M$ of the generalized
eigenvectors of nonzero eigenvalues carries a triangular restriction of $T$ with the eigenvalues on
the diagonal, and the induced operator on $H/M$ is quasinilpotent. The quotient step is needed because these
eigenvectors need not span $H$.

\begin{maintheorem}[Normalized regularization on the positive cone]\label{thm-positive-cone}
For a positive bounded operator $C\in\M$ with $C-1\in\J$, write $\ell(C)=\tau(\log C)\in[-\infty,\infty)$. Then $\ell$
is upper semicontinuous for the trace norm on this set of operators. If moreover $D\geq0$, $D-1\in\J$ and
$\ell(D)>-\infty$, then
\[
 \lim_{\epsilon\downarrow0}\ell\Bigl(\frac{C+\epsilon D}{1+\epsilon}\Bigr)=\ell(C),
\]
in particular for $D=1$.
\end{maintheorem}

The identity map from the sum-norm topology to the trace-norm topology is continuous, since
$\|K\|_1\leq\|K\|+\|K\|_1$. Its inverse need not be continuous: in $L^\infty(0,1)$ the positive functions
$C_n=1+n\mathbf1_{(0,n^{-2})}$ satisfy $\|C_n-1\|_1=1/n$ and $\|C_n-1\|=n$.
Thus Azamov's stated topology alone does not give the assertion of Theorem~\ref{thm-positive-cone}.
There is a relevant earlier account on logarithmically integrable operators: in their type~$\mathrm{II}_\infty$
factor setting, \citet[\S6, p.~958]{DykemaKalton2005} report Brown's upper semicontinuity of the determinant of
$1+T$ in the natural topology on $\mathcal L_{\log}$. For the explicit metric
$d_{\log}(S,T)=\tau\log(1+|S-T|)$ used by
\citet[\S4, Proposition~4.7, pp.~7--9]{DykemaSukochevZanin2015}, the affine injection $C\mapsto C-1$,
with inverse $T\mapsto1+T$ on its image, satisfies
\[
 d_{\log}(C-1,A-1)\leq\|C-A\|_1,\qquad
 \Delta_\tau(1+(C-1))=\exp\ell(C).
\]
The inequality follows from $\log(1+s)\leq s$. We have not checked Brown's original topology against this
explicit metric, and make no priority claim for the semicontinuity statement. The proof below treats the stated
arbitrary semifinite setting directly.

The normalization preserves the domain because
$\bigl((C+\epsilon1)/(1+\epsilon)\bigr)-1=(C-1)/(1+\epsilon)\in\J$.
The functional-calculus identity is
\[
 \log\Bigl(\frac{C+\epsilon1}{1+\epsilon}\Bigr)
 =\log(C+\epsilon1)-\log(1+\epsilon)1.
\]
For $\tau(1)=\infty$, the two terms on the right can have infinite traces even though their difference is
trace class; the trace must be taken after subtracting the operators. The proof bounds the regularized
logarithm by the resolvent identity and uses operator concavity of the logarithm for the lower bound along the
normalized paths.

\begin{maintheorem}[What fails in infinite trace]\label{thm-failures}
Let $\mu_t(X)$ be the decreasing singular-value function of $X$.
\begin{enumerate}[label=(\roman*)]
\item The rearrangement determinant $\exp\int_0^\infty\log\mu_t(X)\,dt$ is not multiplicative on $1+\J$, even for
invertible finite-rank perturbations of the identity in $B(\ell^2)$.
\item No single rule for $0\cdot\infty$ makes an extended-nonnegative determinant on scalar-plus-compact operators
multiplicative while agreeing with the spectral logarithm on positive scalars.
\item $\Delta$ is not continuous for the trace norm, even on invertible elements of $L^\infty([0,1])$.
\item A finite spectral-logarithm determinant of $1+K$, $K$ compact, does not force $K$ to be trace class.
\item The supremum over corners $E$ with $\tau(E)\leq t$ of the corner determinant is not the rearrangement
integral up to $t$, even for a positive scalar in a finite algebra.
\end{enumerate}
\end{maintheorem}

Each part is an explicit example in Section~\ref{sec-failures}; parts (i), (iii) and (v) refute the unrestricted
readings of scans~027--031 and~036. Section~\ref{sec-sources} determines what the dated printed sources say about
the trace formula (Proposition~\ref{prop-sources}), and Section~\ref{sec-open} states what remains open, which is
only historical.

Related recent work: the affine semicircular determinant formula of \citet[Theorem~1.3, pp.~2--3]{Yin2026} assumes a
finite tracial state and a free semicircular pencil, and OpenAI's note on the formalized determinant conjecture works
in a group ring and separates the spectral-logarithm integral from its formalized scope
\citep{OpenAI2026Determinant}. Neither is an input here.

\section{The trace formula: known estimates and the three-sector argument}\label{sec-analytic}

An entire function has \emph{minimal exponential type} if for every $\epsilon>0$ its modulus is at most
$C_\epsilon e^{\epsilon|z|}$, and a \emph{genus-zero product} is $cz^m\prod_j(1-z/z_j)$ with
$\sum_j|z_j|^{-1}<\infty$ and no exponential factor.

\begin{proposition}[Coefficient and eigenvalue estimates; known]\label{prop-coefficient-bounds}
For $T\in\mathcal S_1(H)$ with singular values $s_j(T)$,
\[
 |a_n(T)|\leq\bigl\|\textstyle\bigwedge^nT\bigr\|_1=\sum_{j_1<\cdots<j_n}s_{j_1}(T)\cdots s_{j_n}(T)
 \leq\frac{\|T\|_1^n}{n!}.
\]
For every $\epsilon>0$ there is $C_\epsilon$ with $|F_T(z)|\leq C_\epsilon e^{\epsilon|z|}$, and
$\sum_j|\lambda_j(T)|\leq\|T\|_1$.
\end{proposition}

These are \citet[Lemma~3.1, Theorem~3.4 and Theorem~2.3]{Simon1977}. The eigenvalue estimate uses finite invariant
primary spaces and triangularization in finite dimension, not the trace identity; ordinary eigenvectors alone would
not count a Jordan block with its algebraic multiplicity.

\begin{remark}[Simon's printed calculation]\label{remark-simon}
The printed proof of Simon's Lemma~3.1, equation~(3.2), p.~253, repeats a sum over increasing indices after
inserting $1/n!$ and ends with an equality to $\|T\|_1^n/n!$. The intended identity and bound are
\[
 \sum_{i_1<\cdots<i_n}\prod_{k=1}^ns_{i_k}=\frac1{n!}\sum_{\substack{(i_1,\ldots,i_n)\\\text{distinct}}}
 \prod_{k=1}^ns_{i_k}\leq\frac1{n!}\Bigl(\sum_is_i\Bigr)^n,
\]
since each set of $n$ distinct indices has $n!$ orderings and adding tuples with repeated indices only increases a
nonnegative sum. For a rank-one operator and $n=2$ the left side is zero and the right side positive. The statement
of Lemma~3.1 is correct; only the printed calculation needs this change.
\end{remark}

The notes' argument has to remove a factor $e^{az}$ from a representation of the determinant. Two lemmas make it
work: the first turns a coefficient bound into minimal exponential type, and the second shows that minimal type
excludes $a\neq0$.

\begin{lemma}[Coefficient domination]\label{lemma-domination}
Let $f(z)=\sum_nb_nz^n$ be a nonzero entire function with
\[
 |b_n|\leq[z^n]\Bigl(Kz^q\prod_j(1+u_jz)\Bigr),\qquad K>0,\ q\in\mathbb Z_{\geq0},\ u_j\geq0,\ \sum_ju_j<\infty,
\]
where $[z^n]$ is the coefficient of $z^n$. If the nonzero zeros $z_j$ of $f$, with multiplicity, satisfy
$\sum_j|z_j|^{-1}<\infty$, and $m$ is the order of $f$ at $0$, then $f(z)=\frac{f^{(m)}(0)}{m!}z^m\prod_j(1-z/z_j)$.
The same holds if the bound is by $|[z^n]h|$ for $h(z)=cz^q\prod_j(1+v_jz)$ with $\sum_j|v_j|<\infty$.
\end{lemma}

\begin{proof}
The bound gives $|f(z)|\leq K|z|^q\prod_j(1+u_j|z|)$. Given $\epsilon>0$, split off a finite head so that the
remaining $u_j$ sum to less than $\epsilon/2$; the tail is at most $e^{\epsilon|z|/2}$ and the head, with $|z|^q$, is
a polynomial, at most a constant times $e^{\epsilon|z|/2}$. So $f$ has minimal exponential type. Dividing by its
leading term $cz^m$ keeps the bound outside the unit disc, and the function is bounded on the disc, so Simon's
Theorem~4.1 \citep[pp.~257--258]{Simon1977} applies. For the last assertion, expanding the absolutely convergent
product gives $|[z^n]h|\leq[z^n]\bigl(|c|z^q\prod_j(1+|v_j|z)\bigr)$.
\end{proof}

\begin{lemma}[The three-sector calculation]\label{lemma-three-sector}
Let $f(z)=ce^{az}g(z)$ with $c\neq0$ and $g(z)=z^m\prod_j(1-z/z_j)$, $\sum_j|z_j|^{-1}<\infty$. If $f$ has minimal
exponential type, then $a=0$. In the product of three rotated factors the correct identity is
\[
 g(z)g(\omega z)g(\omega^2z)=z^{3m}\prod_j(1-z^3/z_j^3),\qquad\omega=e^{2\pi i/3}.
\]
\end{lemma}

\begin{proof}
As in the previous proof, $g$ has minimal exponential type. If $a\neq0$, replace $z$ by $(\overline a/|a|)z$ and
absorb a constant into $c$, so that $a>0$. In the sector $|\arg z|\leq\pi/3$ we have $\Re z\geq|z|/2$, so
$|g(z)|=|c|^{-1}e^{-a\Re z}|f(z)|\leq Ce^{-a|z|/4}$. With $d=a/4$ and the global bound $|g(z)|\leq C'e^{d|z|/3}$,
and since one of $z,\omega z,\omega^2z$ always lies in that sector, the product of the three rotated factors is at
most $C(C')^2e^{-d|z|/3}$. It is entire and bounded, hence constant by Liouville's theorem, and it tends to zero, so
it vanishes identically; but a product of three nonzero entire functions is not zero. So $a=0$. The identity follows
from $(1-w)(1-\omega w)(1-\omega^2w)=1-w^3$ and $\omega^{3m}=1$, by locally uniform convergence.
\end{proof}

\emph{What the notes need.} Lemma~\ref{lemma-three-sector} is the calculation of scans~111--112; the general
analytic theorem behind it is Simon's Theorem~4.1. Three corrections are needed to make the notes' argument valid.
First, it needs a product majorant: a coefficient bound controls $|f(z)|$ by the majorant evaluated at $|z|$, not by
the modulus of the majorant at $z$ (the constant $1$ is coefficientwise dominated by $1+z$, which vanishes at
$z=-1$), so the literal sum on scan~111 does not suffice. Second, the rotation making $a$ positive is by
$\overline a/|a|$. Third, three sectors of half-width $\theta$ cover the circle with positive real part exactly when
$\pi/3\leq\theta<\pi/2$; an interval reaching $\pi$ does not work. Two exponents on scan~112 are uncertain in the
transcription; the calculation needs $\omega^2$ and $z^{3m}$, which does not settle the ink.

On scan~071 the reduction to positive Hermitian operators is announced, not carried out, and scans~079--080 are
cancelled working sheets; cancellation is no evidence against a mathematical assertion. A valid route from the
singular-value majorant to the trace formula for nonnormal operators is
Proposition~\ref{prop-coefficient-bounds}, the zero theorem and Lemma~\ref{lemma-domination}; no operator is replaced
by its modulus.

\section{Proof of Theorem~\ref{thm-foundations}}\label{sec-foundations}

The outline is in the introduction; the three steps follow.

\begin{proof}[Proof of Theorem~\ref{thm-foundations}]
Write $F_T(z)=\det(1+zT)=\sum_nz^na_n(T,\ldots,T)$. Grothendieck's normalization is \citet[Chapter~I, \S2,
p.~328, equations~(1)--(4)]{Groth1956Fredholm}: on rank-one arguments the coefficient is $1/n!$ times the
determinant of the pairings. The vanishing rule, Chapter~I, \S1, Proposition~1 and corollary, p.~327, says that the
mixed exterior product vanishes when $k$ arguments equal an operator of rank less than $k$. Chapter~II, \S2,
Proposition~1, pp.~346--348, extends the forms continuously to nuclear operators with the displayed bound in the
Hilbert case (the constant $k_n$ is $1$ on p.~348); trace-class and nuclear norms agree, and continuity extends the
vanishing rule to arbitrary trace-class arguments.

\emph{Step 1: minimal exponential type.} Given $\epsilon>0$, write $T=A+R$ with $A$ of finite rank $m$ and
$\|R\|_1<\epsilon/2$. By multilinearity the terms with more than $m$ copies of $A$ vanish, so for $r=|z|$
\[
 |F_T(z)|\leq\sum_{n\geq0}\sum_{j=0}^{\min(m,n)}\binom nj\frac{r^n}{n!}\|A\|_1^j\|R\|_1^{n-j}
 =e^{r\|R\|_1}\sum_{j=0}^m\frac{(r\|A\|_1)^j}{j!}\leq C_\epsilon e^{\epsilon r},
\]
the fixed polynomial being absorbed into $e^{\epsilon r/2}$. No spectral information is used.

\emph{Step 2: quasinilpotent operators.} If $\sigma(T)\subseteq\{0\}$, the zero theorem \citep[Chapter~II, \S4,
Theorem~2 and corollary, pp.~354--355]{Groth1956Fredholm} makes $F_T$ zero-free, so $F_T=e^h$ with $h(0)=0$ and
$\Re h(z)\leq\epsilon|z|+\log C_\epsilon$. Fix $w$ and a disc of radius $L$ about it, and put
$B=\epsilon(L+|w|)+\log C_\epsilon$. The derivative bound for an analytic function with real part at most $B$ on the
disc gives $|h'(w)|\leq\frac2L\bigl(B-\Re h(w)\bigr)$: if $B-\Re h(w)>0$, apply Schwarz's lemma to
\[
 \frac{(B-h(z))-(B-h(w))}{(B-h(z))+\overline{B-h(w)}},
\]
which maps the disc to the unit disc and vanishes at $w$; if the difference is zero, the maximum principle makes $h$
constant. Letting $L\to\infty$ and then $\epsilon\downarrow0$ gives $h'=0$, so $F_T=1$ and its linear coefficient
gives $\Tr T=0$.

\emph{Step 3: the general case.} Reduce first to the separable reducing space spanned by the ranges of $T$ and $T^*$.
Let $M$ be the closed span of the finite-dimensional primary spaces of the nonzero eigenvalues. Choosing Jordan flags
in these spaces, listing them in turn and applying Gram--Schmidt along the increasing invariant sums gives an
orthonormal basis of $M$ in which $T|_M$ is triangular with diagonal the nonzero eigenvalues counted algebraically.
The restriction is trace class, so its diagonal is absolutely summable and $\Tr(T|_M)=\sum_j\lambda_j(T)$; no
completeness of the generalized eigenvectors is assumed. The compression $Q$ of $T$ to $M^\perp$, which is the
induced operator on $H/M$, is compact with no nonzero spectral value. Indeed, if $\lambda\neq0$ is not in
$\sigma(T)$, the inverse of $T-\lambda$ preserves each primary space and hence $M$, so it induces an inverse on the
quotient. If $\lambda\in\sigma(T)\setminus\{0\}$, the spectral projection of \citet[Chapter~II, \S4, Theorem~4,
pp.~359--361]{Groth1956Fredholm} splits off its primary space $E_\lambda\subseteq M$; on the complementary invariant
space $N$ the operator $T-\lambda$ is invertible, $M=E_\lambda\oplus(M\cap N)$, and the inverse preserves
$M\cap N$, so it induces an inverse on $N/(M\cap N)\simeq H/M$. Thus $Q$ is quasinilpotent and trace class, and
Step~2 gives $\Tr Q=0$. Computing the trace in an orthonormal basis of $M$ followed by one of $M^\perp$,
\[
 \Tr T=\Tr(T|_M)+\Tr Q=\sum_j\lambda_j(T).\qedhere
\]
\end{proof}

\section{The semifinite determinant}\label{sec-semifinite}

We prove Theorem~\ref{thm-positive-cone}, give the corrections needed in the cited noninvertible determinant
argument, and extend the cited product law from Azamov's separable setting to arbitrary semifinite algebras.

\begin{proof}[Proof of Theorem~\ref{thm-positive-cone}]
Since $\log^+s\leq|s-1|$, $\ell(C)$ is defined. For $\delta>0$ let $f_\delta(s)=\log\bigl((s+\delta)/(1+\delta)\bigr)$.
Then $f_\delta(1)=0$, $f_\delta(C)$ has finite trace, and the resolvent identity with the integral formula for the
logarithm gives
\[
 |\tau(f_\delta(C')-f_\delta(C))|\leq\delta^{-1}\|C'-C\|_1,
\]
because the trace norm of the difference of the resolvents at $t$ is at most $\|C'-C\|_1(\delta+t)^{-2}$, whose
integral over $t\geq0$ is $\delta^{-1}\|C'-C\|_1$. On $0\leq s\leq1$ we have $\log s\leq f_\delta(s)$, and on $s\geq1$
we have $\log s-f_\delta(s)\leq\delta(s-1)$, so $\ell(C')\leq\tau(f_\delta(C'))+\delta\|C'-1\|_1$. For $C_n\to C$ in
trace norm take the upper limit and then let $\delta\downarrow0$: on $s<1$ monotone convergence applies to the
negative parts of $f_\delta$, and on $s\geq1$ they are dominated by $s-1$, so $\tau(f_\delta(C))\to\ell(C)$. This is
the upper semicontinuity, and since $(C+\epsilon D)/(1+\epsilon)\to C$ in trace norm, it gives the upper bound for
the limit; if $\ell(C)=-\infty$ we are done.

Otherwise $\log C$ and $\log D$ have finite trace, and operator concavity of the logarithm, followed by the trace,
gives
\[
 \ell\Bigl(\frac{C+\epsilon D}{1+\epsilon}\Bigr)\geq\frac{\ell(C)+\epsilon\ell(D)}{1+\epsilon}.
\]
If either operator is not bounded below, apply this first to $(C+\delta)/(1+\delta)$ and $(D+\delta)/(1+\delta)$,
whose convex combination is normalized in the same way; each logarithm then has finite trace even when $\tau(1)$ is
infinite, and the limit already proved for $f_\delta$ gives the inequality as $\delta\downarrow0$. No multiple of
$\tau(1)$ is subtracted. Operator concavity itself follows by integrating the operator convexity of
$X\mapsto(X+t)^{-1}$ in the resolvent formula for $\log X$, so it holds inside any von Neumann algebra.
\end{proof}

\emph{Corrections to the cited determinant argument.} Azamov's bounded ideal
$\mathcal L^1=\M\cap L^1(\M,\tau)$ (\S1.3.6, p.~18) is our $\J$; its inclusion into the completed
$L^1(\M,\tau)$ sends each operator to itself. In Definition~1.7.9 (p.~57), the integrability test for
$\log_-|A|$ must use this completed space. Indeed, multiplication by $x$ on $L^2(0,1)$ belongs to
$1+L^\infty(0,1)$ and is injective, while $\int_0^1\log x\,dx=-1$ and $\log x$ is unbounded.
The spectral formula therefore gives $e^{-1}$; the printed bounded-ideal zero clause gives zero.
We retain the spectral formula and test the negative logarithm for absolute integrability.

Here is the required repair of Proposition~1.7.18(B), pp.~62--63. For $A=1+K\in\D$, set
\[
 X_\epsilon=A^*A+\epsilon K^*K,\qquad
 f_\epsilon(A)=\tfrac12\tau\log X_\epsilon.
\]
We have $X_\epsilon-1=K+K^*+(1+\epsilon)K^*K\in\J$ and
\[
 X_\epsilon=(1+\epsilon)
 \bigl(K+(1+\epsilon)^{-1}1\bigr)^*\bigl(K+(1+\epsilon)^{-1}1\bigr)
 +\frac{\epsilon}{1+\epsilon}1.
\]
Consequently $f_\epsilon$ is finite and continuous in the sum norm: multiplication is continuous in that
norm, and the resolvent estimate above gives
$|\tau(\log X-\log Y)|\leq c^{-1}\|X-Y\|_1$ for $X,Y\geq c1$ in $\D$.
The same resolvent formula, followed by the normalized logarithmic limits already proved, gives
$\ell(C)\leq\ell(D)$ whenever $0\leq C\leq D$ in $\D$.
Now take $B_\delta=\max(|A|,\delta1)$, $0<\delta<1$.
The identity $|A|-1=(A^*A-1)(|A|+1)^{-1}$ and
$|B_\delta-1|\leq\bigl||A|-1\bigr|$ show that $B_\delta\in\D$.
Order comparison gives
\[
 \log\Delta_\tau(A)\leq f_\epsilon(A)
 \leq\tfrac12\tau\log(B_\delta^2+\epsilon K^*K).
\]
First let $\epsilon\downarrow0$, using the common lower bound $\delta^21$ on the right, and then let
$\delta\downarrow0$, using spectral monotone convergence of the negative logarithmic parts. This proves
\[
 \log\Delta_\tau(A)=\inf_{\epsilon>0}f_\epsilon(A).
\]
Thus the logarithmic determinant is upper semicontinuous in the sum norm, including at $-\infty$.
The source's cutoff must therefore be applied to $|A|$ and belong to $1+\mathcal L^1$; both inequalities
on p.~63 must retain $\lim_{\epsilon\downarrow0}f_\epsilon(A)$ on the left. Without that limit, already
$A=2$ in the scalar algebra gives $f_\epsilon(A)=\frac12\log(4+\epsilon)>\log2$.
The kernel case in Lemma~1.7.17 (p.~61) has determinant zero, with logarithm $-\infty$.

For completeness, the subsequent product argument now applies as follows. For positive $S\in\D$,
$S_n=\max(S,n^{-1}1)$, $n\geq2$, is invertible and
\[
 \|S_n-S\|\leq n^{-1},\qquad
 \|S_n-S\|_1\leq(n-1)^{-1}\|S-1\|_1,\qquad
 \Delta_\tau(S_n)\longrightarrow\Delta_\tau(S).
\]
For positive invertible $T\in\D$, the operators $TS_n^2T$ decrease to $TS^2T$ in the sum norm.
Order comparison and upper semicontinuity therefore give
$\Delta_\tau(S_nT)\to\Delta_\tau(ST)$, so the invertible product law passes to $S,T$.
Next replace arbitrary positive $T$ by $T_n=\max(T,n^{-1}1)$ and use the ordered operators
$ST_n^2S$, together with the adjoint invariance of Lemma~1.7.11. This proves the product law for
all positive $S,T$, including zero determinant values. Finally, the exact modulus identities and adjoint
invariance give
\[
 \Delta_\tau(ST)=\Delta_\tau(|S|T)=\Delta_\tau(T^*|S|)
 =\Delta_\tau(|T^*||S|)=\Delta_\tau(T)\Delta_\tau(S),
\]
which is the arbitrary-factor step of Proposition~1.7.19.

\emph{Arbitrary semifinite algebras.} Azamov's standing Hilbert space is separable (\S1.1.1). To apply the product
law to arbitrary $\M$, write $A=1+K$, $B=1+L$, and let $e_n$ be the join of the spectral projections
$1_{[1/n,\infty)}$ of $|K|,|K^*|,|L|,|L^*|$. These increase, have finite trace, and their supremum $e$ supports $K$
and $L$ on both sides; if $e=0$ there is nothing to prove. Otherwise let $\M_0=W^*(e,K,L)\subset e\M e$, which
contains every $e_n$. The restricted trace is faithful, normal and semifinite on $\M_0$, since for $x\in\M_0^+$ the
elements $x^{1/2}e_nx^{1/2}$ increase to $x$ and have trace at most $\|x\|\tau(e_n)$. The sum of the normal
functionals $x\mapsto2^{-n}\tau(e_nxe_n)/(1+\tau(e_n))$ is faithful; normalized, it is a faithful normal state, and
its GNS representation is separable, because rational $*$-polynomials in $e,K,L$ are norm-dense in the generated
$C^*$-algebra and, by Kaplansky density and normality, their vectors are dense in the cyclic space. Apply the cited
theorem there. On $1-e$ both operators are the identity, so all their trace logarithms, including the value
$-\infty$, are those of the corner.

The identity $\Delta_\tau(B^*A^*AB)=\Delta_\tau(A^*A)\Delta_\tau(B^*B)$ needs only the product law and adjoint
invariance: $B^*A^*AB=(AB)^*(AB)$, so it equals $\Delta_\tau(AB)^2=\Delta_\tau(A)^2\Delta_\tau(B)^2$, also when a factor
is zero. A polar decomposition $B=UL$ gives $B^*H_0B=LU^*H_0UL$, and one may not replace this by $LH_0L$: with $L=1$,
$H_0=\operatorname{diag}(1,2)$ and $U$ the coordinate swap, the two matrices are $\operatorname{diag}(2,1)$ and
$\operatorname{diag}(1,2)$, whose determinants agree only by invariance of the determinant.

\section{What fails in infinite trace}\label{sec-failures}

The examples prove the five assertions of Theorem~\ref{thm-failures}. Example~\ref{example-discontinuity}
shows that trace-norm convergence alone does not imply convergence of the determinant; convergence along the
paths in Theorem~\ref{thm-positive-cone} follows from its proof.

\begin{example}[Part~(i): rearrangement is not multiplicative]\label{example-rearrangement}
In $\M=B(\ell^2(\mathbb N))$ with the usual trace, let $P$ be a rank-one projection, $A=1-P/2$ and $B=1+P$, so
$AB=1$. The decreasing singular-value function
$\mu_t(X)=\inf\{\|X(1-E)\|:E=E^*=E^2,\ \tau(E)\leq t\}$ is identically $1$ for $A$, since the identity on an
infinite-dimensional complement forces norm at least one; for $B$ it is $2$ on $[0,1)$ and $1$ after. The
rearrangement integrals give $1$, $2$ and $1$ for $A$, $B$ and $AB$, so the product law fails; the
spectral-logarithm values are $1/2$, $2$ and $1$, read off the one-dimensional block. This refutes the unqualified
infinite-trace reading of scans~027--030, and Theorem~\ref{thm-fk-known} gives the correct determinant on $1+\J$.
\end{example}

\begin{example}[Part~(ii): no total scalar extension]\label{example-scalar}
On $\ell^2$ the spectral-logarithm values of $2\cdot1$ and $\tfrac12\cdot1$ are $+\infty$ and $0$, and their
product has value $1$; the pair $2\cdot1,\tfrac14\cdot1$ has the same two values and product value $0$, and the pair
$2\cdot1,\tfrac34\cdot1$ has product value $+\infty$. So no single rule for $0\cdot\infty$ works. Moreover, for a
rank-one projection $P$, the operator $2\cdot1-2P$ has infinite positive and infinite negative logarithmic integrals,
so its unregularized trace logarithm is undefined. This obstructs the unrestricted scalar domain, not the
determinant on $1+\J$.
\end{example}

\begin{example}[Part~(iii): trace-norm continuity fails]\label{example-discontinuity}
In $L^\infty([0,1])$ with the integral as trace, let $a_n=e^{-n}$ on $[0,1/n]$ and $a_n=1$ elsewhere. Each $a_n$ is
invertible, $\|a_n-1\|_1=(1-e^{-n})/n\to0$, and $\Delta(a_n)=e^{-1}\neq1=\Delta(1)$. So ordinary trace-norm continuity
cannot justify the extension on scans~028--030; upper semicontinuity and the normalized paths of
Theorem~\ref{thm-positive-cone} are the valid substitute.
\end{example}

\begin{example}[Part~(iv): a finite determinant outside the trace class]\label{example-finite-value}
Let $K=-\operatorname{diag}(1/(2n))$ on $\ell^2$. It is compact, $\sum_n1/(2n)=\infty$, and $1+K$ is positive and
invertible. Since $\log(1-x)\leq-x$ for $0<x<1$, its spectral-logarithm determinant is $0$, a finite value. Its
singular-value function is identically $1$, because infinitely many diagonal entries exceed $1-\epsilon$ for every
$\epsilon>0$ and no finite-rank projection removes them, so the rearrangement determinant is $1$. Both readings
contradict the claim that a finite determinant characterizes trace-class perturbations, with different values
because they evaluate different definitions.
\end{example}

\begin{example}[Part~(v): the corner supremum]\label{example-corner}
Let $\M=L^\infty([0,1])$ with $\tau(1)=1$ and $A=a\cdot1$, $a>0$. For a projection $E$ of trace $s$ the corner
determinant, with the unnormalized restricted trace, is $a^s$, and the zero corner has determinant $1$. Hence for
$0\leq t\leq1$
\[
 \sup_{\tau(E)\leq t}\Delta_E(EAE)=\max(1,a^t),\qquad\exp\int_0^t\log\mu_s(A)\,ds=a^t,
\]
the first by maximizing $a^s$ over $0\leq s\leq t$, all traces being attained by intervals. For $a=1/2$ and $t=1$ the
two sides are $1$ and $1/2$, so the corner formula on scan~031 is false even for a positive scalar. With the strict
inequality of scan~036 the supremum is still $1$ when $a<1$ and $t>0$, since projections of arbitrarily small trace
exist; with the exact-trace constraint the answer is $a^t$.
\end{example}

\section{What the dated printed sources establish}\label{sec-sources}

The following compares published texts and exact proof dependencies; it does not date any undated leaf of the notes.

\begin{proposition}[Published assertions]\label{prop-sources}
The 1951 \emph{Comptes rendus} note announces genus zero for the determinant on Hilbert space. The memoir copyrighted
1955, in its inspected fourth printing, states that conclusion and the continuity of the unordered eigenvalue list
in the $\ell^1$ metric; each suffices for the trace formula. The final text of Bourbaki expos\'e~91, dated June 1957,
states the Hilbert determinant product and extends its coefficient identities to trace-class operators. Lidskii's
1959 endnote independently points to the memoir, and the 1961 trace article uses the Hilbert trace formula as an
input.
\end{proposition}

\begin{proof}[Source comparison]
The last paragraph of \S1 of \citet[p.~1557]{Groth1951CR} asserts genus at most one in general and genus zero on a
Hilbert space, with no normality condition, and promises a detailed exposition elsewhere; the three-page note gives
no proof. Its presentation footnote records 3 December 1951.

In \citet[Chapter~II, \S1, no.~4, p.~13]{GrothPTT1955} the expansion $\det(1-zu)=1-z\Tr u+\cdots$, the
correspondence of zeros with eigenvalues and multiplicities, and Hilbert genus zero for Schatten exponent $p\leq1$
are explicit; together they give the product and trace identities by comparing the coefficients of $z$. The inspected
copy is the fourth printing (1966, copyright 1955), not a collation of the first. Remark~4, pp.~20--22,
distinguishes unordered $p$-summable sequences $\Sigma_{(p)}$ from $\Sigma_{[p]}=\bigcap_{q>p}\Sigma_{(q)}$; its
Hilbert continuity assertion has target $\Sigma_{(p)}$, including $p=1$. With
$d_1(\alpha,\beta)=\inf\sum_j|\alpha_j-\beta_j|$ over enumerations padded with zeros, one has
$|\sum\alpha_j-\sum\beta_j|\leq d_1(\alpha,\beta)$, so for finite-rank $T_n\to T$ in trace norm that continuity gives
$\sum_j\lambda_j(T_n)\to\sum_j\lambda_j(T)$, and the finite-rank trace formula yields the identity. Remark~4 reduces a
Banach-space result to this Hilbert assertion without proving the latter there. In no.~4 the corollary on p.~14
invokes the Hilbert assertion of p.~13, Proposition~1 (pp.~14--16) reduces compositions to it, and Theorem~4
(pp.~16--19) proves the general $2/3$-summability theorem; the canonical product on p.~18 still carries a linear
exponential involving the nuclear trace; that displayed derivation does not itself establish its vanishing
for every trace-class Hilbert operator, whereas p.~13 already asserts Hilbert genus zero. The question
on p.~20 concerns the general Banach-space case. These observations concern these passages, not every page
of every printing.

Bourbaki expos\'e~91 defines Fredholm operators by the completed projective tensor product (\S2, p.~380), hence by
the trace ideal in the Hilbert case, and in \S4(c), formula~(24), p.~383, states the genus-zero product and extends
the coefficient identities~(10), p.~378, to this case \citep{GrothBourbaki91}; the first of them is the trace formula.
The opening page dates the lecture to March 1954 and the final page bears June 1957, so the text supports the dated
final assertion without dating every sentence to the lecture.

The 1956 erratum explains that Hilbert eigenvalue results intended for the Fredholm paper were removed because
Grothendieck considered them essentially contained in Weyl's paper, leaving the memoir's references inadequate
\citep[p.~119]{Groth1956Erratum}. The coefficient and zero-theorem passages used in Theorem~\ref{thm-foundations}
supply its hypotheses; the finite-rank tail, the zero-free logarithm and the quotient step are not printed there.

Lidskii's final paragraph and footnote refer to Weyl's 1949 result and to Grothendieck's memoir, his references 11
and 12 \citep[p.~487]{Lidskii1959}, and say that the relevant facts became known to him after the paper
was prepared for press; the receipt line,
23 November 1958, therefore does not date the endnote. It is a contemporary pointer to the memoir, not evidence that a
particular proof or leaf was printed. Finally \citet[Proposition~(2), remark~(a), p.~142]{GrothTrace1961} uses the
absolute summability and the trace identity for nuclear Hilbert-space operators and, by factoring through Hilbert
space, answers Sikorski's cyclic triple-trace question; the article was received on 20 June 1960, and its reference
to Cartier's Bourbaki lecture of February 1961 is marked as added in proof. Neither date identifies the older leaves.
\end{proof}

The metric \emph{R\'esum\'e} gives different Hilbert-space statements: \S3, no.~6, p.~53 defines $\rho_i(u)$ through
$(u^*u)^{1/2}$; Theorem~5, p.~54 characterizes nuclear Hermitian operators by summable eigenvalues and treats general
$u$ through its modulus; and the following Hilbert--Schmidt identities and note~8~bis, p.~77, concern singular values
and duality \citep{GrothMetricResume}. These passages do not prove the trace formula for nonnormal operators.

\section{What remains open}\label{sec-open}

The product laws above hold on their stated domains. Theorem~\ref{thm-failures} refutes the particular extensions
and continuity assertions specified in its five parts, and the mathematical questions formulated in this paper
have been answered. The historical question that remains is the date and circulation of the cote~1 leaves. The inventory describes undated mathematical notes and a letter of 1953
\citep[presentation p.~9, inventory p.~34]{MontpellierCatalogue2019}, but the folder's date does not date each note,
and neither the 1951 announcement, the later printing of the memoir nor Lidskii's pointer identifies these leaves. A
dated original witness, or an independently dated copy of their argument, would be needed, and claims about the
wording of the memoir's first printing need a collation of that printing. No priority conclusion follows from the
evidence here.

\section*{Who did what, what changed, and where the records are}

The mathematics and first text are AI-produced by GPT-6 Astra (OpenAI), ChatGPT Pro mode, on 29--30 November 2026
(version~1, hexagon:2611.01497v1); the main statements were reconstructed from their statements alone by separate
instances of the same model, and the source comparisons and proofs received further review by the model. Before
posting, on 30 November 2026, Claude Opus~5.5 (Anthropic) at effort max read every proof and page and compared the
invertible determinant theorem with its arXiv source and the calculation in Simon's Lemma~3.1 with the printed page.
Version~2 (2 December 2026) added the references to Brown and Azamov; \S1.7 of Azamov's thesis was opened, Brown's
paper was not. A review by GPT-6 Astra (OpenAI), ChatGPT Pro mode, on 2 December 2026 corrected the topology of
Azamov's semicontinuity statement (operator plus trace norm, not trace norm alone), made the indirect attribution to
Brown explicit, replaced duplicate proofs of the known product law by its citation, added the reduction to a
separable representation, and corrected the locator of Yin's theorem from Theorem~1.1 to Theorem~1.3; a separate
instance checked the positive-cone lemma. On 5 December 2026 Claude Opus~5.5 at effort max read that review and its
proofs.

Version~4 was rewritten in full and by hand on 5 December 2026 by Claude Opus~5.5 (Anthropic) at effort max:
the two questions of the notes are stated at the start in the reader's terms, the known theorems are stated as known
rather than as lettered results, the results proved here are Theorems~\ref{thm-foundations}--\ref{thm-failures} with an
outline of each proof, and the examples are collected as the parts of Theorem~\ref{thm-failures}. It follows every
proof again; no statement was strengthened or weakened. Version~2's Theorems~A and~B (known) are
Theorems~\ref{thm-lidskii-known} and~\ref{thm-fk-known}, its Theorem~C is Theorem~\ref{thm-foundations}, its
Lemma~4.1 is Theorem~\ref{thm-positive-cone}, and its Examples~5.1--5.5 are Theorem~\ref{thm-failures}(i)--(v). An
earlier rewrite of the front parts by Claude Fable~5.2 (Anthropic) at effort max is superseded. No human or formal
verification is claimed. Our text is dedicated to the public domain under CC0~1.0. The finite determinant checks,
source records and check events are in the \href{\workbenchurl}{schemes and moduli workbench}, with permanent record
address \url{\recordurl}; external sources are cited, not redistributed.
On 6--7 December 2026, GPT-6 Astra (OpenAI), ChatGPT Pro mode,
audited version~4, reconstructed Theorems~\mbox{A--C} independently from their statements through separate
instances, corrected the normalization explanation and two overbroad concluding claims, added the bounded
semicontinuity credit and the HKS page correction, supplied the explicit corrections to Azamov's determinant
definition and noninvertible argument, and had separate instances check the revised wording and argument.

\end{document}